\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[bookmarks=false,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\pdftrailerid{}
\hypersetup{pdfcreator={},pdfproducer={},pdfauthor={},pdftitle={},pdfsubject={},pdfkeywords={}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dd}{\,\mathrm d}

\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\pa}[2]{\href{https://henripoincarepapers.univ-nantes.fr/chp/hp-pdf/hp1912jp.pdf\#page=#1}{#2}}
\protected\def\papersubtitle{\normalfont\itshape Identical Moments Do Not Guarantee a Limiting Division of Energy}
\title[Poincaré's 1912 energy partition formula]{Poincaré's 1912 Energy Partition Formula Can Fail\\[5pt]{\papersubtitle}}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026. \quad DOI: \href{https://doi.org/10.5281/zenodo.25809235}{10.5281/zenodo.25809235}}
\begin{document}
\begin{abstract}
In 1912 Poincaré gave a common-parameter formula for the mean energies of two groups of resonators. We give an example in which the exact mean of every resonator is twice the largest value allowed by his formula, at every system size. More strongly, two fixed, smooth, strictly decreasing probability densities can agree in every nonnegative integer moment while their groups exchange the entire excess energy along different sequences of system sizes. With $n$ resonators in each group and total energy $3n$, the first group's mean energy per resonator is $(3+\sin(2\pi\log_2 n))/2+o(1)$. Every split from $(1,2)$ to $(2,1)$ occurs as a subsequential limit. The same oscillation persists for densities arbitrarily close to one another in total variation. The failure concerns the generalization in equation (17 bis) of Poincaré's quantum memoir.
\end{abstract}
\maketitle

\section{The missing parameter}

Poincaré asked whether the law relating the mean energies of two kinds of resonators becomes independent of their relative numbers in a large system. He saw this independence as essential to thermodynamic equilibrium and to the meaning of entropy \cite[\pa{14}{p.~18}]{P}. His answer uses a stationary point. Even bounded analytic weights can leave the stationarity equations without a solution. Where does the excess energy go?

Let $\eta_1,\ldots,\eta_n$ and $\xi_1,\ldots,\xi_p$ be nonnegative energies. Write $S=\sum_i\eta_i+\sum_j\xi_j$. In the notation of \cite[\pa{9}{pp.~13--14}, \pa{27}{pp.~31--32}]{P}, the generalized weight on $S=h$ is proportional to
\begin{equation}\label{prod}
 \prod_{i=1}^n w(\eta_i)\prod_{j=1}^p w_1(\xi_j).
\end{equation}
We integrate in all but one coordinate, replacing that coordinate by $h$ minus the sum of the others, and keep only nonnegative values. This prescription is symmetric. Changing the eliminated coordinate has absolute Jacobian one. For continuous positive weights it is also the limit of Poincaré's thin layer $h<S<h+\dd h$ at each fixed size, by scaling each simplex to the unit simplex and using continuity. Denote the resulting expectations by $Y_n=\E_h\eta_1$ and $X_n=\E_h\xi_1$. In particular
\begin{equation}\label{energy}
 nY_n+pX_n=h.
\end{equation}

Put $\Phi_v(a)=\int_0^\infty e^{-at}v(t)\dd t$ and $m_v(a)=\int_0^\infty t e^{-at}v(t)\dd t/\Phi_v(a)$ whenever both integrals are finite and the denominator is positive. Equation (17 bis) on \pa{28}{p.~32} of \cite{P} gives, for the limiting means,
\begin{equation}\label{claim}
 Y=m_w(a),\qquad X=m_{w_1}(a)
\end{equation}
with the same real $a$. In the interior $m_v=-(\log\Phi_v)'$. We even permit the endpoint when its integrals exist.

\begin{theorem}\label{first}
For $R>0$, $p=n$, $h=2nR$ and $w=w_1=3/(1+t)^4$, both means equal $R$ for every $n\ge1$. For $R>1/2$ no parameter in \eqref{claim} realizes or approximates these means.
\end{theorem}
\begin{proof}
Permutation symmetry and \eqref{energy} give the first assertion. Direct integration gives $\Phi_w(0)=1$ and $m_w(0)=1/2$. For $a<0$ the transform diverges. For $a>0$, differentiation under the integral gives $m_w'(a)=-\var_a(t)<0$ under the normalized tilted weight. Dominated convergence gives the endpoint value. Take $R=1$ for the factor two in the abstract.
\end{proof}

This example preserves $X_n=Y_n$ by symmetry. It disproves the parametrization, leaving the separate question of a limiting division of energy. We answer that question with two different weights having identical moments.

\section{An oscillating division of energy}
Set $s=\log 2$. Let $\log T$ be normal with mean $-s/2$ and variance $s$. Write $\ell$ for the density of $T$, $Q(x)=\PP(T\ge x)$ and $H(x)=\sin(2\pi\log_2 x)$ for $x>0$. Define
\begin{equation}\label{surv}
 f_a(x)=\int_x^\infty \ell(t)\big(1+aH(t)\big)\dd t
 \qquad (x\ge0,\ -1\le a\le1).
\end{equation}

\begin{theorem}\label{strong}
The functions $f_a$ are bounded, strictly positive, strictly decreasing $C^\infty$ probability densities on $[0,\infty)$. For $r=0,1,\ldots$,
\begin{equation}\label{mom}
 \int_0^\infty x^r f_a(x)\dd x=\frac{2^{r(r+1)/2}}{r+1}.
\end{equation}
Use $w=f_1$, $w_1=f_{-1}$ in \eqref{prod}, set $p=n$ and take $h=(2+d)n$ with fixed $d>0$. Then
\begin{equation}\label{result}
 Y_n=1+\frac d2(1+H(dn))+O_d(1/\log n),\quad
 X_n=1+\frac d2(1-H(dn))+O_d(1/\log n).
\end{equation}
The set of subsequential limits of $(X_n,Y_n)$ is the entire segment joining $(1,1+d)$ and $(1+d,1)$.
\end{theorem}

The oscillation is in the size of the system. Each size describes a static probability law. The means in \eqref{result} are expectations. A typical configuration has almost all the excess in a single coordinate, even when the two expected shares are equal.

\begin{proof}[Proof of the regularity and moment assertions]
The lognormal density is
\[
 \ell(t)=\frac{1}{t\sqrt{2\pi s}}
       \exp\!\left(-\frac{(\log t+s/2)^2}{2s}\right).
\]
Every derivative of $\ell(t)(1+aH(t))$ tends to zero at zero, since differentiating only introduces powers of $1/t$, polynomials in $\log t$ and bounded trigonometric factors in addition to the Gaussian. Constant extension of $f_a$ to the left gives smoothness at zero. Every positive interval contains a subinterval on which the integrand is positive, proving strict decrease and positivity.

Weighting by $T^j$ shifts the normal mean of $\log T$ to $(j-1/2)s$ and contributes the factor $2^{j(j-1)/2}$. For integer $j$ the sine is odd about this shifted mean in log coordinates. Thus $\E[T^j H(T)]=0$. In particular $f_a(0)=1$. Tonelli's theorem gives \eqref{mom} by integrating $x^r$ from $0$ to $t$ first. The free means are one and the second moments are $8/3$.
\end{proof}

The moment cancellation uses the classical lognormal construction \cite{Heyde}. Since each perturbed lognormal has mean one, \eqref{surv} is its stationary-excess density \cite{Whitt}. The integration in \eqref{surv} ensures strict decrease, but it could in principle wash out the oscillation. The next lemma shows why it preserves it.

\section{The energy shell}
Throughout this section $L=\log n$, $D=n/L^2$, $B=n/L^6$ and $d>0$ is fixed. Constants may depend on $d$. All probabilities without a subscript refer to independent variables before restriction to the shell.

\begin{lemma}\label{tails}
Uniformly for $|x-dn|\le 3D$ and $|a|\le1$,
\[
 f_a(x)=Q(dn)\{1+aH(dn)+O(1/L)\}.
\]
Moreover
\begin{equation}\label{tailsize}
 \log Q(dn)=-\frac{L^2}{2s}+O(L),\qquad
 Q(B)+\int_B^\infty Q(t)\dd t
 \le \exp\!\left(-\frac{L^2}{2s}+O(L\log L)\right).
\end{equation}
\end{lemma}
\begin{proof}
Let $z=(\log x+s/2)/\sqrt s$ and write $\varphi$ for the standard normal density and $\bar\Phi$ for its upper tail. For $z\ge1$,
\[
 e^{-3/2}\varphi(z)/z\le\bar\Phi(z)\le\varphi(z)/z.
\]
Integrate just over $[z,z+1/z]$ for the lower bound and replace $1$ by $t/z$ in the integrand for the upper bound. These inequalities give \eqref{tailsize}, using also $\int_B^\infty Q(t)\dd t\le\E[T\ind_{\{T>B\}}]$, a shifted Gaussian tail by the same square completion as in \eqref{mom}.

The logarithmic derivative of $Q$ with respect to $\log x$ is $-\varphi(z)/(\sqrt s\,\bar\Phi(z))=O(L)$ in the indicated window. Hence $Q(x)/Q(dn)=1+O(1/L)$. Shifting the Gaussian integral gives, for $v\ge0$,
\[
 \PP(\log(T/x)>v\mid T\ge x)
 \le \exp\!\left(-v(\log x+s/2)/s\right).
\]
The conditional mean of $\log(T/x)$ is therefore $O(1/L)$. The sine is $2\pi/s$-Lipschitz in log coordinates, so $\E[H(T)\mid T\ge x]=H(dn)+O(1/L)$. Multiply by $Q(x)$. The error is additive inside the braces even at a zero of $1+aH(dn)$.
\end{proof}

\begin{lemma}\label{trunc}
Let $U_1,\ldots,U_m$ be independent with densities from \eqref{surv}, $m\le 2n$. For all sufficiently large $n$,
\[
 \PP\left(\max_i U_i\le B,\ \left|\sum_i(U_i-1)\right|>D\right)
 \le 2e^{-L^4/2}.
\]
\end{lemma}
\begin{proof}
For $b=\pm 1/B$ and $x\ge0$,
\[
 \ind_{\{x\le B\}} e^{b(x-1)}
 \le 1+b(x-1)+b^2(x-1)^2 .
\]
On $x\le B$ use $|b(x-1)|\le1$ and the exponential series. For $x>B$ the quadratic is positive. The expectation is at most $\exp(5/(3B^2))$ by \eqref{mom}. Markov's inequality for each sign gives the sum of two bounds $\exp(-D/B+5m/(3B^2))$. Now $D/B=L^4$ and $n/B^2=o(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{strong}, continued]
We compute contributions to the density of $S$ at $h=(2+d)n$. This avoids interpreting probability-zero events by informal conditioning. For a region of the shell, eliminate one coordinate and integrate its density at the required value against the independent law of all the others, retaining the specified restrictions. We may choose the eliminated coordinate separately in each integral.

\smallskip
\noindent\emph{Two or more coordinates above $B$.}
Sum over ordered pairs and eliminate the first member. Its density is bounded by $2Q(B)$ while the second exceeds $B$ with probability at most $2\int_B^\infty Q(t)\dd t$. Thus the total contribution is at most
\[
 16n^2 Q(B)\int_B^\infty Q(t)\dd t=o(nQ(dn)/L)
\]
by \eqref{tailsize}. The loss from counting configurations more than once is harmless for this upper bound.

\smallskip
\noindent\emph{No coordinate above $B$.}
Eliminate one coordinate. The others sum to at least $h-B$, exceeding their mean by $dn+1-B>D$. The eliminated density is at most one. Lemma~\ref{trunc} bounds the contribution by $2e^{-L^4/2}=o(nQ(dn)/L)$.

\smallskip
\noindent\emph{Exactly one coordinate above $B$.}
Fix its position and eliminate it. Call the remaining configuration good if every remaining coordinate is at most $B$ and each of the two group sums differs by at most $D$ from its remaining count. The free probability of this event is $1-o(1/L)$ by the union bound, \eqref{tailsize} and Lemma~\ref{trunc}. Among configurations with every remaining coordinate at most $B$, the ones violating either sum bound contribute at most $4e^{-L^4/2}$ per position. This estimate uses the bounded density of the eliminated coordinate and remains negligible after summing over all $2n$ positions.

On a good configuration the required energy lies in $dn+1+[-2D,2D]$, hence exceeds $B$. Lemma~\ref{tails} gives the two good contributions after summing over the $n$ positions in each group,
\[
 C_\pm=nQ(dn)\{1\pm H(dn)+O(1/L)\}.
\]
The total density is $2nQ(dn)(1+O(1/L))$. The probability of a good configuration with the large coordinate in the first group is therefore $(1+H(dn))/2+O(1/L)$. Its group average is $1+d+O(1/L^2)$, by subtracting the other group's sum from $h$. When the second group has the large coordinate the first average is $1+O(1/L^2)$. All group averages are bounded by $2+d$, including on discarded configurations. Taking expectations proves \eqref{result}.

Finally, take $n_j=\lfloor 2^{j+r}/d\rfloor$ for any real $r$. Then $\log_2(dn_j)-j\to r$. The sine assumes every value from $-1$ to $1$, and \eqref{result} excludes limits outside the segment.
\end{proof}

\section{Consequences and the historical claim}

\begin{corollary}\label{close}
For each $\epsilon>0$ the two weights can be chosen at total variation distance at most $\epsilon$ from one another and from the unit exponential law, with matching nonnegative integer moments and with the same limits \eqref{result}.
\end{corollary}
\begin{proof}
Use $g_\pm(x)=(1-\rho)e^{-x}+\rho f_{\pm1}(x)$ with fixed $0<\rho<\min(1,\epsilon)$. Total variation is taken as half the $L^1$ distance. Both means remain one, the variances remain bounded by $5/3$, and the moments agree by linearity. In the window of Lemma~\ref{tails} the exponential is $o(Q(dn)/L)$. Both good contributions acquire the same factor $\rho$, and the discarded terms are still $o(n\rho Q(dn)/L)$ by the same bounds. The factor cancels. The conclusion is for fixed $\rho$ as $n\to\infty$.
\end{proof}

Even the limiting value of $X_n$ need not determine that of $Y_n$ across different energy levels. With $d=1$ and $n=2^j$ the pair tends to $(3/2,3/2)$. With $d=2$ and $n=\lfloor 2^{j+1/12}\rfloor$ it tends to $(3/2,5/2)$. The population ratio is one in both cases.

The weights of Theorem~\ref{strong} themselves also preclude \eqref{claim}. For $b>0$, finiteness of $M=\int e^{bx}f_a(x)\dd x$ would bound the $r$th moment by $M(r/b)^r$, since $x\le(r/b)e^{bx/r}$ for $x\ge0$ and $r>0$. This contradicts \eqref{mom}. For $t\ge0$, integrating
\[
 (x-1)e^{-tx}\le (x-1)e^{-t}
\]
against $f_a$ shows that the tilted mean is at most one. The actual means sum to $2+d$. This also rules out common parameters varying with $n$.

\medskip
\noindent\emph{How soon is the oscillation visible?}
For $d=1$, at $n=304$ the leading term is already within $0.00005$ of two, yet the estimated mean is only about $1.65$. Even at $n=19{,}484$ the gap is about $0.13$. The comparison illustrates the slow convergence allowed by \eqref{result}.

\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$n$ per group & Estimated $Y_n$ & $(3+\sin(2\pi\log_2 n))/2$\\
\midrule
256 & 1.484 & 1.500\\
304 & 1.648 & 2.000\\
431 & 1.292 & 1.000\\
$1{,}218$ & 1.798 & 2.000\\
$1{,}722$ & 1.188 & 1.000\\
$19{,}484$ & 1.867 & 2.000\\
$27{,}554$ & 1.127 & 1.000\\
\bottomrule
\end{tabular}
\end{center}

For the middle column we used the exact convolution identity
\[
 Y_n=\frac{(g*f_1^{*(n-1)}*f_{-1}^{*n})(3n)}
 {(f_1^{*n}*f_{-1}^{*n})(3n)},\qquad g(x)=xf_1(x).
\]
It follows by inserting $\eta_1$ in the shell integral. To resolve a small tail density, we truncated both weights and multiplied each by $e^{cx}$ with the same $c>0$. The common factor $e^{3cn}$ cancels on the shell. We used Gaussian quadrature and padded discrete Fourier transforms. Halving the mesh from $1/4$ to $1/8$, then changing the cutoff, tilt and padding, left all displayed digits unchanged. These are numerical estimates. The proof uses none of them.

\clearpage
\noindent\emph{Where the stationary-point argument enters.}
In his calculation with a classical bath, Poincaré allows contour deformation in the right half-plane \cite[\pa{20}{p.~24}]{P}. He makes the argument conditional on the path passing through the maximizing element, ``\emph{pourvu toutefois que le chemin d'intégration passe par cet élément}'' \cite[\pa{21}{p.~25}]{P}, and says he will deform the path accordingly. Paul \cite[\S5]{Paul} identifies the maximum as an assumption in this calculation. Fowler \cite{Fowler} examines a separate step, the use of Fourier inversion to recover a weight from its transform.

The generalization comes in \S10. Poincaré allows a second weight and introduces a second transform variable \cite[\pa{27}{p.~31}]{P}. To see what this changes, take $p=n$ and write $e=h/n$. If the first group receives energy $n\omega$, the second receives $n(e-\omega)$. The logarithm of the factor raised to the $n$th power, evaluated at real transform variables $a,a_1$, is
\[
 \mathcal L=\log\Phi_w(a)+\log\Phi_{w_1}(a_1)+a\omega+a_1(e-\omega).
\]
Setting the three partial derivatives to zero gives
\[
 \omega=m_w(a),\qquad e-\omega=m_{w_1}(a_1),\qquad a=a_1.
\]
Poincaré presents the resulting (17 bis) as ``\emph{la loi suivante pour la partition de l'énergie}'' \cite[\pa{28}{p.~32}]{P}. The last equation forces a common parameter. The first two require it to satisfy
\[
 m_w(a)+m_{w_1}(a)=e.
\]
In Theorem~\ref{first} the left side is at most one and the right side is $2R>1$. No contour deformation can supply the missing real parameter. At the boundary of the transform domain the partial derivatives need not vanish.

\smallskip
\noindent\emph{Why the classical bath is different.}
For the classical bath $w_1=1$ of \cite[\pa{22}{p.~26}, (17)]{P} the equation is $m_w(t)+k/t=h/n$ with $k=p/n$. For positive continuous bounded or polynomially growing $w$ this left side decreases continuously from infinity to zero on $t>0$. For the limit at infinity, bound the numerator from $x\ge\epsilon$ by $e^{-(t-1)\epsilon}\int x e^{-x}w(x)\dd x$ and bound the denominator below on $[0,\epsilon/2]$. Thus the specific existence obstruction disappears. Poincaré gives physical reasons for the bath choice on \pa{28}{pp.~32--33}. Our counterexamples concern the generalized product model. They leave the inversion of Planck's radiation law and its interpretation in terms of quantum discontinuity \cite{N,Pr} untouched.

\smallskip
\noindent\emph{Related work.}
Evans, Majumdar and Zia \cite{EMZ} explicitly identify the absence of a real saddle above a critical density. Theorem~\ref{first} gives a short way to see its effect on \eqref{claim}. The concentration of an excess in one summand is classical \cite{AL,God}. For inhomogeneous product measures see Chleboun and Grosskinsky \cite{CG}, and for the sensitivity of the selected summand to its individual law see Corberi \cite{Cor}. Here neither group permanently dominates. The logarithmic phase of the excess selects the group, even though their unconditioned moments agree at every nonnegative integer order. The proof estimates both contributions on one scale, avoiding an assumption that their tail ratio has a limit.

\clearpage
\section{Formal verification}
The companion archive in the same Zenodo record (\href{https://doi.org/10.5281/zenodo.25809235}{10.5281/zenodo.25809235}) is
\begin{center}
\small\nolinkurl{Poincares_1912_Energy_Partition_Formula_Can_Fail.zip}
\end{center}
It contains \texttt{Partition.lean} and \texttt{Audit.lean} for Lean~4.28.0 and Mathlib v4.28.0. The script \texttt{shell\_table.py} reproduces the numerical comparison in \S4. The proof of \eqref{result} works directly with the constrained integrals, for every fixed $d>0$ and every mixture fraction $0<\rho\le1$. Taking $\rho=1$ recovers the original pair.

The formal definition \texttt{shellMean} eliminates a largest coordinate. A point with $k$ equal maxima contributes $1/k$ in each of the $k$ corresponding integrals. The weights sum to one. Permutation symmetry within each group leaves two representative integrals, each with multiplicity $n$, which cancels in the ratio. The numerator uses the realized group average. The formal proof uses cutoffs $B=(dn)^{9/10}$ and $D=B(\log_2(dn))^3$ for large $n$.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Result\\
\midrule
\texttt{rational\_failure} & Exact mean and lower bound on the parameter error\\
\texttt{smooth}, \texttt{strict\_dec}, \texttt{moments} & Regularity, strict decrease and the moment formula\\
\texttt{count\_once}, \texttt{normalization} & Tie weights and positivity at every positive size\\
\texttt{chart\_estimate} & Integrated error after eliminating a largest coordinate\\
\texttt{physical\_rate}, \texttt{shell\_segment} & Error of order $1/\log n$ and exact set of limit pairs\\
\texttt{arbitrarily\_close} & Total variation, moment equality and nonconvergence\\
\texttt{headline} & The oscillation in the abstract for $d=1$\\
\bottomrule
\end{tabular}
\end{center}
The identification of this shell convention with the thin-layer limit and the reading of Poincaré's text are given in the paper. The Lean proof takes the shell integrals as its starting point.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}


\begin{thebibliography}{99}
\bibitem{AL} I. Armendáriz and M. Loulakis, \href{https://doi.org/10.1016/j.spa.2011.01.011}{Conditional distribution of heavy tailed random variables on large deviations of their sum}, Stochastic Process. Appl. \textbf{121} (2011), 1138--1147.
\bibitem{CG} P. Chleboun and S. Grosskinsky, \href{https://doi.org/10.1007/s10955-013-0844-3}{Condensation in stochastic particle systems with stationary product measures}, J. Stat. Phys. \textbf{154} (2014), 432--465.
\bibitem{Cor} F. Corberi, \href{https://doi.org/10.1088/1751-8113/48/46/465003}{Large deviations, condensation and giant response in a statistical system}, J. Phys. A \textbf{48} (2015), 465003.
\bibitem{EMZ} M. R. Evans, S. N. Majumdar and R. K. P. Zia, \href{https://doi.org/10.1007/s10955-006-9046-6}{Canonical analysis of condensation in factorised steady states}, J. Stat. Phys. \textbf{123} (2006), 357--390.
\bibitem{Fowler} R. H. Fowler, \href{https://doi.org/10.1098/rspa.1921.0061}{A simple extension of Fourier's integral theorem and some physical applications, in particular to the theory of quanta}, Proc. Roy. Soc. London Ser. A \textbf{99} (1921), 462--471.
\bibitem{God} C. Godrèche, \href{https://doi.org/10.1088/1742-5468/ab1c4f}{Condensation for random variables conditioned by the value of their sum}, J. Stat. Mech. (2019), 063207. \href{https://doi.org/10.1088/1742-5468/ab7810}{Erratum}, ibid. (2020), 049902.
\bibitem{Heyde} C. C. Heyde, \href{https://doi.org/10.1111/j.2517-6161.1963.tb00521.x}{On a property of the lognormal distribution}, J. Roy. Statist. Soc. Ser. B \textbf{25} (1963), 392--393.
\bibitem{N} J. D. Norton, \href{https://doi.org/10.1007/BF01255831}{The determination of theory by evidence: the case for quantum discontinuity, 1900--1915}, Synthese \textbf{97} (1993), 1--31.
\bibitem{Paul} T. Paul, \href{https://doi.org/10.4000/noesis.1786}{Poincaré et les quanta}, Noesis \textbf{17} (2010), 175--185. \href{https://arxiv.org/abs/0901.3209}{arXiv:0901.3209}.
\bibitem{P} H. Poincaré, \href{https://doi.org/10.1051/jphystap:0191200200500}{Sur la théorie des quanta}, J. Phys. Théor. Appl. (5) \textbf{2} (1912), 5--34. \pa{1}{Original printing}.
\bibitem{Pr} J. J. Prentis, \href{https://doi.org/10.1119/1.17919}{Poincaré's proof of the quantum discontinuity of nature}, Amer. J. Phys. \textbf{63} (1995), 339--350.
\bibitem{Whitt} W. Whitt, \href{https://www.columbia.edu/~ww2040/RenewalPrStationaryExcessOp.pdf}{The renewal-process stationary-excess operator}, J. Appl. Probab. \textbf{22} (1985), 156--167.
\end{thebibliography}
\end{document}